%% file: inner-product.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\input{shared/preamble}

\input{shared/authors}
\title{\bfseries Inner Product Is Outside the\\Communication Polynomial Hierarchy}
\paperauthors
\date{}
\hypersetup{pdftitle={Inner Product Is Outside the Communication Polynomial Hierarchy},
  pdfauthor={\paperpdfauthor}}
\begin{document}
\maketitle
\paperemails
\begin{abstract}
\input{sections/00_abstract}
\end{abstract}
\input{sections/01_introduction}
\input{sections/02_overview}
\input{sections/03_rigidity}
\input{sections/04_communication}

\input{disclosure-and-acknowledgments.tex}

\input{sections/references}

\appendix
\crefalias{section}{appendix}
\input{sections/05_appendix}

\end{document}

%% file: shared/preamble.tex
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{iftex}
\ifPDFTeX\usepackage[T1]{fontenc}\fi
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{aliascnt}
\usepackage{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\definecolor{ink}{RGB}{26,58,102}
\definecolor{accent}{RGB}{0,109,104}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\sharedtheorem}[3]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}%
  \crefname{#1}{#2}{#3}\Crefname{#1}{#2}{#3}}
\crefname{theorem}{Theorem}{Theorems}\Crefname{theorem}{Theorem}{Theorems}
\sharedtheorem{lemma}{Lemma}{Lemmas}
\sharedtheorem{proposition}{Proposition}{Propositions}
\newcommand{\F}{\mathbb F}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\supp}{supp}
\newcommand{\IP}{\mathrm{IP}}
\newcommand{\PH}{\mathsf{PH}^{\mathrm{cc}}}
\newcommand{\PS}{\mathsf{PSPACE}^{\mathrm{cc}}}
\newcommand{\eps}{\varepsilon}

%% file: shared/authors.tex
\newcommand{\paperauthors}{%
  \author{Scott Duke Kominers\thanks{Harvard University and a16z Frontier Research. \href{mailto:kominers@fas.harvard.edu}{\texttt{kominers@fas.harvard.edu}}.}%
    \and Justin Thaler\thanks{a16z Frontier Research and Georgetown University. \href{mailto:justin.r.thaler@gmail.com}{\texttt{justin.r.thaler@gmail.com}}.}}}
\newcommand{\paperpdfauthor}{Scott Duke Kominers and Justin Thaler}
\newcommand{\paperemails}{}

%% file: sections/00_abstract.tex
Using OpenAI's spectral plane theorem and rectangle formula, we show that inner product modulo~$2$ lies in $\PS\setminus\PH$, separating the communication polynomial hierarchy from communication polynomial space. We prove this via a matrix rigidity lower bound: changing at most $1\%$ of the entries of the $2^n\times2^n$ Walsh--Hadamard matrix leaves rank $2^{\Omega(\sqrt n)}$ over every field of characteristic other than~$2$. This is nearly tight: slightly refining an argument of Alman and Williams, we show that over every field of fixed odd characteristic, changing at most $1\%$ of the entries can reduce the rank to $2^{\sqrt n\,2^{O(\log^* n)}}$. The same rigidity lower bound implies that every public-coin Arthur--Merlin communication protocol for inner product with error at most $1/3$ requires $\Omega(\sqrt n)$ bits, even with free public randomness.

%% file: sections/01_introduction.tex
\section{Introduction}

Babai, Frankl, and Simon~\cite{bfs} introduced communication analogues of the standard Turing machine complexity classes, among them the polynomial hierarchy $\PH$ and polynomial space $\PS$. Alice holds $x\in\{0,1\}^n$, Bob holds $y\in\{0,1\}^n$, and they want to compute a Boolean function $f(x,y)$. The class $\PH$ consists of the functions computed by constant-depth AND/OR formulas of size $2^{(\log n)^{O(1)}}$ whose inputs are \emph{rectangles}, functions of the form $a(x)\wedge b(y)$, which Bob can evaluate once Alice sends him the bit $a(x)$. The class $\PS$ allows depth $(\log n)^{O(1)}$.\footnote{Throughout, $\log$ denotes the base-$2$ logarithm.} \Cref{amproof} gives the precise definitions.

As is well known, the inner product function
\[
 \IP_n(x,y)=\sum_{i=1}^n x_i y_i \pmod 2
\]
lies in $\PS$. Each term $x_iy_i$ is a rectangle, and a balanced tree of XOR gates computes the parity of the $n$ terms. Written with AND and OR gates, with negations pushed to the leaves, the tree has depth $O(\log n)$. Whether constant depth suffices, that is, whether $\IP$ lies in $\PH$, has remained open, as has the separation of $\PH$ from $\PS$. Razborov and Sherstov~\cite{rs} noted that no explicit function was known to lie outside even the second level $\Sigma_2^{\mathsf{cc}}$ of the hierarchy, and pointed to matrix rigidity lower bounds as a route to such results.

We show that $\IP$ is not in $\PH$. The proof builds on two theorems of OpenAI, the spectral plane theorem and the rectangle formula~\cite[Theorems~2.1 and~2.2]{fft}, which OpenAI has also formalized in Lean~\cite{oailean}. We describe them in \cref{prior}.

\begin{theorem}\label{main}
$\IP\in\PS\setminus\PH$. In particular, $\PH\ne\PS$.
\end{theorem}

The proof is quantitative. For fixed $d\ge1$ and $0<\eta\le1/2$, even a randomized depth-$d$ formula needs $2^{\Omega_{d,\eta}(n^{1/(2d)})}$ leaves to compute $\IP_n$ with probability at least $1/2+\eta$ on uniform inputs (\cref{depth}).

\paragraph{Matrix rigidity.}
Write $N=2^n$, and let $W_n$ be the $N\times N$ Walsh--Hadamard matrix, with entries $W_n(x,y)=(-1)^{\IP_n(x,y)}$. Razborov~\cite{raz} reduced proving lower bounds against $\PH$ to proving matrix rigidity lower bounds. In our setting his argument~\cite{raz,wun,al} shows the following. If inner product had constant-depth formulas as above, we could change at most $1\%$ of the entries of $W_n$ and obtain a matrix of rank $2^{(\log n)^{O(1)}}$ over $\F_3$. We prove a quantitative version for randomized formulas in \cref{comm}. Our main technical result rules out such a matrix. Lokam~\cite[Corollary~2.5 and Theorem~4.1]{lokam} proved a rigidity lower bound for Hadamard matrices when the changes are bounded in absolute value, and observed that a strengthening of it for $W_n$ would place $\IP$ in $\PS\setminus\PH$.

For an $N\times N$ matrix $M$ over a field $K$, define its \emph{rank-$r$ rigidity}
\[
        R_M^K(r)=\min_{\rank_K L\le r}\,|\supp(M-L)|,\qquad \supp S=\{(i,j):S_{ij}\ne0\},
\]
the least number of entries of $M$ that must be changed to bring its rank down to at most $r$. We prove rigidity for every character table of a finite abelian group, of which $W_n$ is one. Let $G$ be a finite abelian group of order $N$, and let $e$ be the largest order of an element of $G$. Call a field $K$ \emph{admissible} for $G$ if $N$ is invertible in $K$ and $K$ contains a primitive $e$-th root of unity. Then $G$ has exactly $N$ characters, that is, homomorphisms $\chi:G\to K^\times$. The \emph{character table} $F$ of $G$ has rows indexed by the characters, columns indexed by the elements $g\in G$, and entries $F_{\chi,g}=\chi(g)$. For $G=(\mathbb Z/2\mathbb Z)^n$ we have $e=2$, so $K$ is admissible exactly when $\operatorname{char}K\ne2$, and the character table is $W_n$, since $\chi_x(y)=(-1)^{x\cdot y}$.

\begin{theorem}[Rigidity of character tables]\label{walsh}
Let $K$ be admissible for $G$ and let $m=\log_2 N$. If $N\ge N_0$ for a suitable absolute constant $N_0$, then
\[
              R_F^K\bigl(\lfloor 2^{\sqrt m/2}\rfloor\bigr)>N^2/100.
\]
In particular, $R_{W_n}^K(\lfloor 2^{\sqrt n/2}\rfloor)>4^n/100$ for every sufficiently large $n$ and every field $K$ of characteristic other than~$2$.
\end{theorem}

At the same error fraction over $\F_3$, Alman~\cite[Theorem~1]{alman} proved that the rank of $W_n$ stays above $\lfloor n^2/80\rfloor$ for $n\ge2000$. Razborov's argument needs a rank lower bound that exceeds every quasipolynomial $2^{(\log n)^c}$, which \cref{walsh} provides and a polynomial bound does not. In the other direction, Alman and Williams~\cite[Theorem~1.2]{aw} showed that changing at most $1\%$ of the entries of $W_n$ suffices to reduce its rank to $2^{O(\sqrt n\log n)}$. So Alman and Williams already imply that \cref{walsh} is essentially tight. For completeness, we refine their bound slightly in \cref{upper}; over fields of fixed odd characteristic, the refinement nearly removes the logarithmic factor in the exponent.

\begin{proposition}[Walsh--Hadamard matrix rigidity upper bounds]\label{upperprop}
Changing at most $4^n/100$ entries of $W_n$ suffices to bring its rank down to
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item $2^{O(\sqrt{n\log n})}$ over every field, and
\item $2^{\sqrt n\,2^{O(\log^*n)}}$ over every field of characteristic $p$, for each fixed odd prime $p$, where the constant in $O(\log^*n)$ depends on $p$.
\end{enumerate}
\end{proposition}

Alman and Williams~\cite[Theorem~1.1]{aw} also showed that for every sufficiently small $\eps>0$, changing at most $N^{1+\eps}$ entries of $W_n$ suffices to reduce its rank to $N^{1-f(\eps)}$, where $f(\eps)=\Theta(\eps^2/\log(1/\eps))$. While this rules out Valiant's approach to linear circuit lower bounds for $W_n$~\cite{val}, which requires rigidity at nearly linear rank, we can still use the rigidity of $W_n$ to prove $\IP\notin\PH$ (\cref{main}), because a much smaller target rank suffices there: $2^{\sqrt n/2}$, with at most $1\%$ of the entries changed.

\subsection{Other implications}\label{implications}

\paragraph{Arthur--Merlin communication.}
In an Arthur--Merlin communication protocol, Alice, Bob and Merlin see a public random string. Merlin knows both inputs and chooses a certificate after seeing the string. Merlin broadcasts the certificate to Alice and Bob, who then run an arbitrary deterministic communication protocol. The cost counts the certificate and the communication between Alice and Bob. The public coins are free. The class $\mathsf{AM}^{\mathsf{cc}}$ consists of problems with polylogarithmic-cost protocols and error at most $1/3$.

Babai, Frankl and Simon~\cite[Section~9]{bfs} already noted that the Arthur--Merlin paradigm yields further communication complexity classes. Lokam~\cite{lokam} related lower bounds against $\mathsf{AM}^{\mathsf{cc}}$ to matrix rigidity, and observed that a strong enough rigidity lower bound for $W_n$ would place $\IP$ outside $\mathsf{AM}^{\mathsf{cc}}$, which is the route we take in this paper. Klauck~\cite{kla03} called for lower bounds on Arthur--Merlin communication and later identified them as a first step toward separating $\Sigma_2^{\mathsf{cc}}$ from $\Pi_2^{\mathsf{cc}}$~\cite{kla11}. Chakrabarti et al.~\cite{ccmtv} raised the same problem in the context of verifiable stream computation, and characterized $\mathsf{AM}^{\mathsf{cc}}$ in terms of online communication models. G\"o\"os, Pitassi and Watson~\cite[Section~9]{gpwam} asked for an explicit function requiring $\omega(\log n)$ bits of Arthur--Merlin communication. We answer their question.

\begin{theorem}[Arthur--Merlin communication]\label{am}
Every public-coin Arthur--Merlin communication protocol for $\IP_n$ with completeness at least $2/3$ and soundness at most $1/3$ costs $\Omega(\sqrt n)$ bits, even when public randomness is free.
\end{theorem}

The containment $\mathsf{AM}^{\mathsf{cc}}\subseteq\PH$ and \cref{main} already rule out polylogarithmic cost. For the quantitative bound, note that for each public string, acceptance is an OR of rectangles, one for each certificate and accepting transcript. A protocol of cost $c$ is therefore a randomized formula of depth $1$ with $2^{O(c)}$ leaves, and the depth-$1$ case of \cref{depth} gives $c=\Omega(\sqrt n)$. \Cref{amproof} gives the full argument and treats other conventions for randomness and error. By a simulation of Chakrabarti et al.~\cite[Theorem~5.13]{ccmtv}, \cref{am} also gives an $n^{\Omega_k(1)}$ lower bound for $\IP_n$ in their online models $\mathsf{OIP}^{[k]}_+$ for every constant $k$, and hence on the verifier's space plus the communication of every streaming interactive proof for $\IP_n$ with a constant number $k$ of rounds, answering a question they highlighted.

\paragraph{Constant-depth circuits with parity gates.}
Consider a depth-$d$ $\mathsf{AC}^0$ circuit of size $s$ with an extra bottom layer of parity gates. Each parity has the form $a(x)\oplus b(y)$. At an OR parent, write it as the union of the two rectangles where $(a(x),b(y))$ is $(0,1)$ or $(1,0)$. At an AND parent, write it as the intersection of the complements of the two rectangles where the pair is $(0,0)$ or $(1,1)$. Thus when we unroll the circuit, we can merge each parity's OR or AND into its parent. The resulting rectangle formula has depth at most $d$ and at most $2s^d$ leaves. By \cref{depth}, computing $\IP_n$ with probability at least $1/2+\eta$ on uniform inputs therefore requires size $2^{\Omega_{d,\eta}(n^{1/(2d)})}$.

Servedio and Viola~\cite{sv} asked for a superpolynomial lower bound of this kind. For arbitrary constant depth, the best previous lower bounds were polynomial in $n$. Counting the layer of parity gates in the depth, Cheraghchi et al.~\cite{cgjwx} showed that such circuits of depth $k$ need size $\Omega(n^{1+4^{-k}})$, and Bun, Kothari and Thaler~\cite{bkt} showed that such circuits of depth $k+1$, for $k\ge4$, need size $n^{1/(1-2^{-k})-o(1)}$ even to compute $\IP_n$ on slightly more than half of the inputs.

Servedio and Viola~\cite{sv} also asked for an explicit function that disagrees with every real polynomial with few monomials on many inputs. Each monomial in the $\pm1$ inputs factors into a function of $x$ and a function of $y$, so a polynomial with at most $R$ monomials gives a matrix of rank at most $R$. Thus by \cref{walsh} over $\mathbb R$, for large $n$ the sign function $(-1)^{\IP_n(x,y)}$ disagrees with every such polynomial with $R\le2^{\sqrt n/2}$ on more than $1\%$ of the inputs.

\subsection{OpenAI's Fourier lower bound}\label{prior}

OpenAI~\cite{fft} asks how many gates it takes to multiply a vector by the character table $F$ of a finite abelian group.

\paragraph{The Fourier circuit theorem.}
A linear gate computes $au+bv$ from two available values, with arbitrary $a,b\in K$, and gates may reuse intermediate results. OpenAI~\cite[Theorem~1.1]{fft} proves that the minimum number $C_K(F)$ of gates needed to compute $v\mapsto Fv$ satisfies
\[
       cN\sqrt{\log N}\ \le\ C_K(F)\
       \le\ C_\eps N(\log N)^{1/2+\eps}
\]
for an absolute constant $c>0$ and a constant $C_\eps$ for each fixed $\eps>0$. Thus the optimal exponent on $\log N$ is $1/2$, whereas the usual fast Walsh--Hadamard transform uses $O(N\log N)$ gates. The lower bound holds even per transform for a circuit that computes the transforms of many independent inputs together.

\paragraph{What the circuit lower bound gives for rigidity.}
OpenAI's circuit lower bound still holds after a low-rank matrix and a sparse matrix are added to $F$. Taking the circuit to be zero in their Theorem~1.2 gives, for absolute constants $\beta,\gamma>0$,
\[
            R_F^K(\lfloor\beta N\rfloor)>\gamma N\,2^{\sqrt{\log_2 N}/8}.
\]
This allows the large target rank $\beta N$, but the number of changes it guarantees is a vanishing fraction of the $N^2$ entries. For $W_n$, Tomar~\cite[Corollary~5.13(b)]{tomar} applies a related bound to smaller submatrices and obtains $\Omega((N^2/r)2^{\sqrt{\log r}/8})$ changes at target rank $r$, for $1\le r\le cN$, under his Hypothesis~F, which states that Theorem~1.2 of OpenAI's companion paper~\cite{eu} holds in dimension $2$. OpenAI proves that theorem in~\cite{eu}, and their Lean development verifies the case of dimension $2$ over every field (\texttt{matrix\_spectral\_plane}~\cite{oailean}). Tomar's bound guarantees a fraction of order $2^{\sqrt{\log r}/8}/r$ of the entries, which still tends to $0$ as $r$ grows. Razborov's argument needs the opposite tradeoff: a target rank of only $2^{(\log n)^{O(1)}}$, but a constant fraction of changed entries.

Our proof uses two geometric results underlying OpenAI's circuit lower bound, which we now describe.

\paragraph{Prices of tensors.}
A linear circuit can reuse intermediate results, and the lower bound $C_K(F)\ge cN\sqrt{\log N}$ has to account for this reuse. OpenAI's tool is a price for tensors. Here a tensor is an array $T(a_1,\dots,a_k)$ of field elements, each index $a_\ell$ ranging over a finite set. A \emph{placement} assigns each index $a_\ell$ a point $P_\ell\in\mathbb R^2$. For example, in $T(i,j,k)$ we might place $i$ and $j$ at $(0,0)$ and $k$ at $(1,0)$. These points stay fixed as $i,j,k$ range over their values. For each nonzero placed tensor $T$, OpenAI assigns a real number $H(T)$, its \emph{price}. A companion paper constructs the price as a general tool~\cite[Theorem~1.1]{eu}, and the Fourier paper states the planar case as its spectral plane theorem~\cite[Theorem~2.1]{fft}, which we restate as \cref{spectral}.

All the tensors we construct are built from the \emph{copy tensor} $\mathrm{COPY}_q(a_1,\dots,a_k)$, which equals $1$ if $a_1=\dots=a_k$ and $0$ otherwise, with each $a_\ell\in\{1,\dots,q\}$. Our proof uses the following properties of the price.
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item\label{prop:copy} \emph{Copy tensors.} The price of $\mathrm{COPY}_q$ is $\Delta\log q$, where $\Delta$ is the semiperimeter of the convex hull of the points holding its indices. For two points, $\Delta$ is their distance.
\item\label{prop:products} \emph{Products.} The product $T(a)\,T'(b)$ of two nonzero placed tensors with disjoint sets of indices has price at most $H(T)+H(T')$.
\item\label{prop:local} \emph{Local operations.} Fix a point $P$ and write $T(a,c)$, where $a$ is the tuple of indices placed at $P$ and $c$ collects the remaining indices. In the example above, taking $P=(0,0)$ gives $a=(i,j)$ and $c=k$. For any fixed array $\Gamma$, replacing $T$ by $T'(b,c)=\sum_a T(a,c)\Gamma(a,b)$ does not increase the price when $T'\ne0$. The new indices $b$ are placed at $P$. If $b$ is empty, the operation sums out the indices at $P$ with weights $\Gamma(a)$.
\item\label{prop:convex} \emph{Convexity and scaling.} The price of a fixed tensor is a convex function of the positions of its indices, and scaling all positions by $\lambda\ge0$ multiplies the price by $\lambda$.
\item\label{prop:subadd} \emph{Adding tensors.} At fixed positions whose convex hull has semiperimeter $\Delta>0$, two tensors $T,T'$ with the same indices satisfy $2^{H(T+T')/\Delta}\le2^{H(T)/\Delta}+2^{H(T')/\Delta}$, where $2^{H/\Delta}$ is taken to be $0$ for the zero tensor.
\end{enumerate}
Properties~\ref{prop:copy}--\ref{prop:local} give upper bounds on prices: build a tensor from copy tensors by products and local operations, and add up the prices of the copy tensors.

\paragraph{Placing a matrix on a rectangle.}
An $N\times N$ matrix $M$ is a tensor with two indices, $M(i,j)=M_{ij}$. OpenAI's lower bound instead uses the four-index tensor
\begin{equation}\label{CM}
 C_M(i,j,i',j')=\begin{cases}M_{ij}&\text{if $i=i'$ and $j=j'$,}\\0&\text{otherwise.}\end{cases}
\end{equation}
Thus $C_M$ is $M$ with its row index and its column index each written twice, so its two row indices $i,i'$ and its two column indices $j,j'$ can sit at four different points. Our rigidity proof writes a character table as $F=L+S$, with $L$ of low rank and $S$ sparse, and compares the prices of $C_L$, $C_S$ and $C_F$. Put $i$ and $i'$ at the left corners $A,A'$ of a rectangle of height $h$ and width $w$, and $j$ and $j'$ at the right corners $B,B'$ (\cref{fig:collapse}, center). The following construction builds $C_M$ from two copy tensors, for any matrix $M$. Take a copy tensor on $i$ at $A$, $i'$ at $A'$ and a new index $k$ at the center $O$ of the rectangle, and another copy tensor on $j$ at $B$, $j'$ at $B'$ and a new index $l$ at $O$. By Properties~\ref{prop:copy} and~\ref{prop:products}, the product of these two copy tensors has price at most $\log N$ times the sum of the semiperimeters of the triangles $AA'O$ and $BB'O$, which is $h+\sqrt{h^2+w^2}$. Then multiply by $M_{kl}$ and sum over $k$ and $l$. Since $k$ and $l$ both sit at $O$, this is a local operation at $O$, with the array $\Gamma(k,l)=M_{kl}$ and no new indices, so by Property~\ref{prop:local} it does not increase the price. The result is $\sum_{k,l}\mathrm{COPY}_N(i,i',k)\,\mathrm{COPY}_N(j,j',l)\,M_{kl}=C_M(i,j,i',j')$. So for every nonzero $N\times N$ matrix $M$, the price of $C_M$ is at most $(h+\sqrt{h^2+w^2})\log N$. OpenAI's \emph{rectangle formula}~\cite[Theorem~2.2]{fft} says that for character tables this construction is optimal: on the rectangle of height $h$ and width $w$,
\begin{equation}\label{rectformula}
 H(C_F)=\bigl(h+\sqrt{h^2+w^2}\bigr)\log N.
\end{equation}
Thus on every rectangle, the price of $C_F$ is the largest among the prices of $C_M$ over all nonzero $N\times N$ matrices $M$.

\input{sections/figures/overview}

\subsection{Our techniques}\label{ideas}

\paragraph{Reducing rigidity lower bounds to bounds on prices.}
Suppose, for contradiction, that changing at most $s$ entries of a character table $F$ produces a matrix $L$ of rank at most $r$. Then $F=L+S$, where $S=F-L$ is nonzero only at the changed entries, so $S$ has at most $s$ nonzero entries. Recall from \cref{CM} that for an $N\times N$ matrix $M$, the tensor $C_M(i,j,i',j')$ equals $M_{ij}$ if $i=i'$ and $j=j'$, and $0$ otherwise. We apply this to $M=F$, $M=L$ and $M=S$.

Place the four indices of $C_M$ at the corners of a rectangle of height $h$ and width $w$, using the same rectangle with $h+w>0$ for all three matrices, and write $\Phi(M)=2^{H(C_M)/\Delta}$ for $M\ne0$ and $\Phi(0)=0$. Here $H(C_M)$ is the price of $C_M$ at this placement, which exists by OpenAI's spectral plane theorem (\cref{spectral}), and $\Delta=h+w$ is the semiperimeter of the rectangle. Since $C_F=C_L+C_S$, Property~\ref{prop:subadd} gives
\[
 \Phi(F)\le\Phi(L)+\Phi(S).
\]
The rectangle formula (\cref{rectformula}) gives the left side exactly:
\[
 \Phi(F)=N^{(h+\sqrt{h^2+w^2})/(h+w)}.
\]
So to prove the rigidity lower bound, it suffices to show that $\Phi(L)+\Phi(S)<\Phi(F)$ for every matrix $L$ of rank at most $r$ and every matrix $S$ with at most $s$ nonzero entries, since this contradicts the displayed inequality. We bound $\Phi(L)$ using only the rank of $L$, and $\Phi(S)$ using only the number of nonzero entries of $S$.

\paragraph{Collapsed rectangles measure rank and support.}
Consider a nonzero matrix $M$. If exactly one of $h$ and $w$ is $0$, the rectangle is a segment, and the four indices of $C_M$ sit at only its two endpoints (\cref{fig:collapse}, left and right). Treat the two indices at each endpoint as a single index that ranges over pairs. For example, at height $0$ the pair $(i,i')$ at the left endpoint becomes one index with $N^2$ possible values. Then $C_M$ is an ordinary $N^2\times N^2$ matrix, with rows indexed by the pair at one endpoint and columns indexed by the pair at the other.

As we now explain, the price of $C_M$ on such a segment is at most the length of the segment times the logarithm of the rank of this matrix. Let $q$ be that rank, and write $C_M=UV$, where $U$ has $q$ columns and $V$ has $q$ rows; every matrix of rank $q$ factors this way. Start from the copy tensor $\mathrm{COPY}_q(\ell,\ell')$ with $\ell$ at one endpoint and $\ell'$ at the other, which costs the length of the segment times $\log q$ by Property~\ref{prop:copy}. A local operation (Property~\ref{prop:local}) at the first endpoint replaces $\ell$ by the row index of $C_M$, with weights from $U$, and a local operation at the second endpoint replaces $\ell'$ by the column index, with weights from $V$. The result is $UV=C_M$.
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item At height $0$, $i$ and $i'$ sit at the left endpoint and $j$ and $j'$ at the right, at distance $w$. As a matrix, $C_M$ has entry $M_{ij}$ in row $(i,i')$ and column $(j,j')$ when $i=i'$ and $j=j'$, and $0$ otherwise. Deleting the rows with $i\ne i'$ and columns with $j\ne j'$ leaves $M$ and does not change the rank. So this matrix has rank $\rank M$, and the price of $C_M$ on the segment is at most $w\log\rank M$.
\item At width $0$, $i$ and $j$ sit at the top endpoint and $i'$ and $j'$ at the bottom, at distance $h$. Now $C_M$ has entry $M_{ij}$ in row $(i,j)$ and column $(i',j')$ when $(i,j)=(i',j')$, and $0$ otherwise. So it is a diagonal matrix with the entries of $M$ on its diagonal, and its rank is the number $|\supp M|$ of nonzero entries of $M$. The price of $C_M$ on the segment is at most $h\log|\supp M|$.
\end{itemize}
Intuitively, the horizontal segment separates the row indices from the column indices, so the price of $C_M$ on it measures how much rows and columns interact, which is the rank. The vertical segment separates the two copies of each position $(i,j)$, so the price of $C_M$ on it measures how many positions must be copied, which is the number of nonzero entries. Both bounds are equalities (\cref{prices}(iii)).

\paragraph{Split the same rectangle differently for each term.}
By convexity and scaling (Property~\ref{prop:convex}), the price of $C_M$ is subadditive in the dimensions of the rectangle: the price on the rectangle of height $h+h'$ and width $w+w'$ is at most the sum of the prices on the rectangles of dimensions $(h,w)$ and $(h',w')$. Property~\ref{prop:subadd} gives $\Phi(F)\le\Phi(L)+\Phi(S)$ only when $C_F$, $C_L$ and $C_S$ are placed on the same rectangle. But to bound the price of $C_L$ on that rectangle we may split its dimensions one way, and to bound the price of $C_S$ another way.

Why split at all? The bounds that use the rank of $L$ or the sparsity of $S$ hold only on segments. Moreover, each matrix is cheap in only one direction. On a horizontal segment the price of $C_L$ is governed by the rank of $L$, but on a vertical segment it may be as large as that of $C_F$, since all $N^2$ entries of $L$ may be nonzero. Likewise, the price of $C_S$ is small on a vertical segment, but on a horizontal segment it may be as large as that of $C_F$, since $S$ may have full rank. Splitting the dimensions of the rectangle lets us charge each matrix mainly in the direction in which it is cheap: $L$ pays for the width through its rank, and $S$ pays for the height through its sparsity.

\paragraph{Use a tall, thin rectangle.}
When $w$ is small compared with $h$, the diagonal of the rectangle is only slightly longer than its height:
\[
 \sqrt{h^2+w^2}=h\sqrt{1+(w/h)^2}\approx h\Bigl(1+\frac{w^2}{2h^2}\Bigr)=h+\frac{w^2}{2h},
\]
using $\sqrt{1+x}\approx1+x/2$ for small $x$. So by the rectangle formula, the price of $C_F$ on the rectangle is
\[
 \bigl(h+\sqrt{h^2+w^2}\bigr)\log N\approx2h\log N+\frac{w^2}{2h}\log N.
\]
The first term, $2h\log N=h\log|\supp F|$, is the price of $C_F$ on the vertical segment of height $h$. Thus a small width $w$ adds about $\tfrac{w^2}{2h}\log N$ to this price. For the width we choose below, the increase in our bound for $C_L$ is only about half as large. For $C_S$ it is about twice as large, but we save enough on the vertical segment to compensate.

\input{sections/figures/splits-intro}

\paragraph{The two splits.}
Take height $1$ and width $w$ (\cref{fig:splits-intro}). Since $\Phi(0)=0$, we need price bounds only for nonzero summands. For $L$ we split off the whole height, writing $(1,w)=(1,0)+(0,w)$. On the vertical segment the price of $C_L$ is at most $\log|\supp L|\le2\log N$, since $L$ has at most $N^2$ nonzero entries. On the horizontal segment it is at most $w\log\rank L\le w\log r$. Adding the two gives an upper bound of $2\log N+w\log r$ on the price of $C_L$.

For $S$, the price of $C_S$ on a horizontal segment of length $w$ can be as large as $w\log N$, since $S$ may have full rank. So we split off only half the height, writing $(1,w)=(1/2,0)+(1/2,w)$. On the vertical segment the price of $C_S$ is at most $\tfrac12\log s$. On the remaining rectangle the center construction in \cref{fig:collapse} bounds the price of $C_S$ by $(1/2+\sqrt{1/4+w^2})\log N\le(1+w^2)\log N$. So in our bound on the price of $C_S$, the width adds only $w^2\log N$.

\paragraph{Choosing the width and comparing the prices.}
Write $m=\log_2 N$ and take $r=2^{\sqrt m/2}$ and $s=N^2/100$ as in \cref{walsh}. We want the width to add more to the price of $C_F$ than to our bound for $C_L$, while preserving enough of the saving from the sparsity of $S$. The width adds about $w^2m/2$ to the price of $C_F$ and exactly $w\log r=w\sqrt m/2$ to our bound for $C_L$. Taking $w=2/\sqrt m$ makes the first increase about $2$ and the second $1$.

What does this choice cost us for $C_S$? The width adds $w^2m=4$ to our bound, but on the vertical segment of height $1/2$ we pay only $\tfrac12\log s=m-\log 10$ instead of $m$. Thus the rectangle formula and the two splits give
\[
\begin{aligned}
 H(C_F)&=(1+\sqrt{1+w^2})m
          &&=2m+2+o(1),\\
 H(C_L)&\le 2m+w\log r
          &&=2m+1,\\
 H(C_S)&\le \tfrac12\log s+(1+w^2)m
          &&=2m+4-\log 10.
\end{aligned}
\]
The first line uses $\sqrt{1+w^2}=1+w^2/2+O(w^4)$.

Recall that $\Phi(M)=2^{H(C_M)/\Delta}$ for $M\ne0$, where $\Delta=1+w$. The common term $2m$ contributes a factor of $2^{2m/\Delta}$ to all three estimates. Substituting into $\Phi(F)\le\Phi(L)+\Phi(S)$ and dividing by this factor gives
\[
 2^{(2+o(1))/\Delta}\le 2^{1/\Delta}+2^{(4-\log 10)/\Delta}.
\]
If such decompositions existed for arbitrarily large $N$, then letting $N\to\infty$ and using $\Delta\to1$ would give
\[
 4\le 2+\frac{16}{10}=3.6,
\]
a contradiction. \Cref{proof} gives the formal argument.

\paragraph{What is new.}
Almost all of the ingredients above are OpenAI's: the prices and their properties, the rectangle formula, and splitting a rectangle into segments to bound the price of a low-rank or a sparse matrix~\cite{fft,oailean}. What we add to the proof of \cref{walsh} is the split for the sparse matrix $S$. OpenAI's Lean development bounds a low-rank matrix by splitting off part of the width, as we do for $L$, and a sparse matrix by splitting the rectangle into a segment of height $0$ and one of width $0$~\cite{oailean}. On our thin rectangle, that split would bound the price of $C_S$ on the segment of height $0$ by $w\log\rank S$, which can be as large as $w\log N=2\sqrt m$ and swamps the constant gaps in the comparison above. Our split instead keeps half of the height in a rectangle with the full width, where the center construction bounds the price of $C_S$ without using the rank of $S$. This lets us bound the prices of $C_L$ and $C_S$ on the same thin rectangle, which gives rigidity in the regime that Razborov's argument needs.

An earlier note~\cite{square} uses a square to show that every synchronous depth-$2$ linear circuit computing the Fourier transform $v\mapsto Fv$ needs at least $2N^{(1+\sqrt2)/2}$ wires. However, the resulting rigidity bound is too weak to rule out reducing the rank of $F$ to $r$ by changing at most $1\%$ of its entries. Expanding $L$ into $r$ rank-$1$ matrices and splitting $S$ into individual rows gives $\Phi(L)\le rN$ and $\Phi(S)\le\sqrt{N|\supp S|}$. Since $\Phi(F)=N^{(1+\sqrt2)/2}$, it follows that for $r\le N^{(\sqrt2-1)/2}/2$ at least $N^{\sqrt2}/4$ entries must change. The resulting lower bound on the fraction of entries that must change is $1/(4N^{2-\sqrt2})$, which tends to $0$ as $N$ grows.

\subsection{Formalization}\label{formal}
We have verified in Lean that OpenAI's spectral plane theorem implies \cref{walsh,am,depth}, \cref{agreement} and the lower bound $\IP\notin\PH$ of \cref{main}. The Lean proof of \cref{walsh} uses different splits and a separate argument for small groups to obtain the same bound for every $N\ge2$. We have also verified both parts of \cref{upperprop} independently of the spectral plane theorem. OpenAI has formalized the spectral plane theorem as \texttt{matrix\_spectral\_plane}~\cite{oailean}. End to end, including that formalization, all of these proofs use only Lean's standard axioms. Our Lean development is available at \url{https://github.com/GUJustin/inner-product-ph-lean}.

%% file: sections/figures/overview.tex
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round,
    point/.style={circle,fill=ink,inner sep=1.65pt},every node/.style={outer sep=1pt}]
  \fill[ink!10] (-1.48,.74)--(-1.48,-.74)--(0,0)--cycle;
  \fill[accent!12] (1.48,.74)--(1.48,-.74)--(0,0)--cycle;
  \draw[ink!52] (-1.48,.74)--node[above]{$w$}(1.48,.74)
                      (-1.48,-.74)--(1.48,-.74);
  \draw[ink,thick] (-1.48,.74)--node[left]{$h$}(-1.48,-.74)--(0,0)--cycle;
  \draw[accent,thick] (1.48,.74)--(1.48,-.74)--(0,0)--cycle;
  \node[point,label=above:{$i$},label=left:{$A$}] at (-1.48,.74){};
  \node[point,label=below:{$i'$},label=left:{$A'$}] at (-1.48,-.74){};
  \node[point,fill=accent,label=above:{$j$},label=right:{$B$}] at (1.48,.74){};
  \node[point,fill=accent,label=below:{$j'$},label=right:{$B'$}] at (1.48,-.74){};
  \node[point,fill=black,label=above:{$O$}] at (0,0){};
  \draw[-{Stealth[length=2mm]},black!65] (-2.05,0)--node[above]{$h=0$}(-3.12,0);
  \draw[-{Stealth[length=2mm]},black!65] (2.05,0)--node[above]{$w=0$}(3.12,0);
  \draw[thick,ink] (-6.22,0)--node[below]{$w$}(-3.92,0);
  \node[point,label=above:{$(i,i')$}] at (-6.22,0){};
  \node[point,fill=accent,label=above:{$(j,j')$}] at (-3.92,0){};
  \draw[thick,accent] (5.09,.74)--node[right]{$h$}(5.09,-.74);
  \node[point,label=left:{$(i,j)$}] at (5.09,.74){};
  \node[point,label=left:{$(i',j')$}] at (5.09,-.74){};
  \node at (-5.07,-1.53){$w\log\rank M$};
  \node at (0,-1.53){$(h+\sqrt{h^2+w^2})\log N$};
  \node at (5.09,-1.53){$h\log|\supp M|$};
\end{tikzpicture}
\caption{Three constructions of $C_M$ from copy tensors, following
\cite[Figure~1]{fft}, with the resulting upper bound on its price below
each. Center: on a rectangle of height $h$ and width $w$, one copy
tensor carries the row index from $i$ and $i'$ to an index $k$ at the
center $O$, and another carries the column index from $j$ and $j'$ to
an index $l$ at $O$. A local operation at $O$ then multiplies by
$M_{kl}$ and sums over $k$ and $l$. Left: at height $0$, $(i,i')$ and $(j,j')$
sit at two points at distance $w$. Right: at width $0$, $(i,j)$ and
$(i',j')$ sit at two points at distance $h$.}
\label{fig:collapse}
\end{figure}

%% file: sections/figures/splits-intro.tex
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round]
  \def\H{1.6}\def\W{0.7}
  \begin{scope}[yshift=0cm]
    \node[anchor=east] at (-0.5,\H/2) {$C_L$};
    \draw[ink,thick,fill=ink!10] (0,0) rectangle (\W,\H);
    \node at (\W/2,-0.35) {height $1$, width $w$};
    \node at (2.0,\H/2) {$\le$};
    \draw[ink,very thick] (3.2,0)--(3.2,\H);
    \node at (3.2,-0.35) {height $1$};
    \node[align=center] at (3.2,-1.1) {price $\le\log|\supp L|$\\$\le2\log N$};
    \node at (5.6,\H/2) {$+$};
    \draw[accent,very thick] (8.0,\H/2)--(8.0+\W,\H/2);
    \node at (8.0+\W/2,-0.35) {width $w$};
    \node[align=center] at (8.0+\W/2,-1.1) {price $\le w\log\rank L$\\$\le w\log r$};
  \end{scope}
  \begin{scope}[yshift=-3.7cm]
    \node[anchor=east] at (-0.5,\H/2) {$C_S$};
    \draw[ink,thick,fill=ink!10] (0,0) rectangle (\W,\H);
    \node at (\W/2,-0.35) {height $1$, width $w$};
    \node at (2.0,\H/2) {$\le$};
    \draw[ink,very thick] (3.2,\H/4)--(3.2,3*\H/4);
    \node at (3.2,-0.35) {height $1/2$};
    \node[align=center] at (3.2,-1.1) {price $\le\tfrac12\log|\supp S|$\\$\le\tfrac12\log s$};
    \node at (5.6,\H/2) {$+$};
    \draw[ink,thick,fill=ink!10] (8.0,\H/4) rectangle (8.0+\W,3*\H/4);
    \node at (8.0+\W/2,-0.35) {height $1/2$, width $w$};
    \node[align=center] at (8.0+\W/2,-1.1) {price $\le(1/2+\sqrt{1/4+w^2})\log N$\\$\le(1+w^2)\log N$};
  \end{scope}
\end{tikzpicture}
\caption{The two splits of the rectangle of height $1$ and width $w$.
Each piece is labeled with its dimensions and, below them, an upper
bound on the price of the tensor on that piece. Top: for $C_L$ we split
off the whole height. On the vertical segment the price of $C_L$ is at
most that of $C_F$, since every $N\times N$ matrix has at most $N^2$
nonzero entries. On the horizontal segment it is small because $L$ has
low rank. Bottom: for $C_S$ we split off half of the height. On the
vertical segment the price of $C_S$ is small because $S$ is sparse. On
the remaining rectangle, which has the full width $w$, the center
construction of \cref{fig:collapse} bounds the price of $C_S$.}
\label{fig:splits-intro}
\end{figure}

%% file: sections/02_overview.tex
\section{The spectral plane theorem and prices on rectangles}\label{geometry}

This section states OpenAI's spectral plane theorem, derives from it
the properties of the price listed in \cref{prior}, and proves in
\cref{prices} the facts about prices that the proof of \cref{walsh}
uses.

\paragraph{Tensors at points.}
Fix a finite nonempty set $X$ of distinct points in the plane, and consider tensors
whose indices sit at the points of $X$. As in OpenAI's work, all indices
at one point are treated as a single index, ranging over the tuples of
their values. So such a tensor is an array $T(a)$, where
$a=(a_x)_{x\in X}$ has one index $a_x$ at each point $x$, ranging over
a finite set $\mathcal A_x$. When $X$ has two points, $T$ is a matrix. Let $T'(b)$
be a second such tensor, with $b_x$ ranging over $\mathcal B_x$.
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item The \emph{tensor product} $T\otimes T'$ has the index
$(a_x,b_x)\in \mathcal A_x\times\mathcal B_x$ at each point $x$, and
$(T\otimes T')(a,b)=T(a)\,T'(b)$. For matrices it is the Kronecker
product.
\item The \emph{direct sum} $T\oplus T'$ has an index $c_x$ ranging
over the disjoint union of $\mathcal A_x$ and $\mathcal B_x$ at each point $x$. Its entry
at $c=(c_x)_{x\in X}$ is $T(c)$ if every $c_x$ lies in $\mathcal A_x$, it is $T'(c)$ if every $c_x$ lies
in $\mathcal B_x$, and it is $0$ otherwise. For matrices it is the
block-diagonal matrix with blocks $T$ and $T'$.
\end{itemize}

\begin{theorem}[Spectral plane theorem, OpenAI~{\cite[Theorem~2.1]{fft}}]\label{spectral}
Over any algebraically closed field, one can assign a real price $H(T)$
to each nonzero tensor $T$ whose indices are placed at points of the
plane, such that the following hold. Let $X$ be the set of points at
which the indices of $T$ are placed, and let $\Delta(X)$ be the semiperimeter of the
convex hull of $X$, or its length if $X$ lies on a line.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item If $X$ is a single point, then $H(T)=0$. Otherwise there is a
function $\Phi_X$ on tensors with indices at the points of $X$ such that
$H(T)=\Delta(X)\log\Phi_X(T)$. The function $\Phi_X$ is additive on direct sums,
multiplicative on tensor products and $0$ on the zero tensor, and it
does not increase under a local operation at a single point. Adding an
index with a single value at an unused point does not change the price.
\item A copy tensor $\mathrm{COPY}_q$ with one index at each point of $X$
has price $\Delta(X)\log q$.
\item For a fixed tensor, the price is jointly convex and positively
homogeneous in the positions of its indices. Translating all the positions
by the same vector leaves the price unchanged.
\end{enumerate}
\end{theorem}

OpenAI calls $\Phi_X$ a \emph{spectral point}, because it is a point of
Strassen's asymptotic spectrum of tensors~\cite{eu}. Their theorem also
includes a copying inequality and a closedness property, which we do
not use.

\paragraph{The properties in \cref{prior}.}
Property~\ref{prop:copy} is part~(ii) of \cref{spectral},
Property~\ref{prop:convex} is part~(iii), and Property~\ref{prop:local}
is the statement about local operations in part~(i). 

For Property~\ref{prop:products}, let $X$ be the set of points at which
the indices of $T$ are placed, let $Y$ be the same set for $T'$, and let
$Z=X\cup Y$ be the set of all points used by either tensor. The sets $X$
and $Y$ may overlap. At each point of $Z$ outside $X$, add to $T$ a
dummy index $z$ that takes a single value and sits at that point; the
new array is $T(a,z)=T(a)$. Its entries are those of $T$, and by
part~(i) of \cref{spectral} its price is that of $T$, but now $T$ has an
index at every point of $Z$. Do the same for $T'$. Grouping the indices
at each point of $Z$ into one index, as in the paragraph on tensors at
points, the product $T(a)\,T'(b)$ becomes the tensor product
$T\otimes T'$ on $Z$. If $Z$ has at least two points, multiplicativity
of $\Phi_Z$ gives
\[
 H(TT')=\Delta(Z)\log\bigl(\Phi_Z(T)\,\Phi_Z(T')\bigr)=H(T)+H(T').
\]
If $Z$ is a single point, all three prices are $0$.

For Property~\ref{prop:subadd}, let $T$ and $T'$ have the same index
sets, so that $\mathcal A_x=\mathcal B_x$ for each $x$. As in the
definition of the direct sum, write the entries of $T\oplus T'$ as
$(T\oplus T')(c)$, where $c=(c_x)_{x\in X}$ and $c_x$ is the index at the
point $x$. Here $c_x$ ranges over two copies of $\mathcal A_x$; write its
values as $(e,1)$ in the first copy and $(e,2)$ in the second, for
$e\in\mathcal A_x$. At each point $x$, apply the local operation that
forgets the copy: it replaces $c_x=(e,k)$ by the index $e$, using the
array $\Gamma_x((e,k),e')$ that equals $1$ if $e=e'$ and $0$ otherwise.
After doing this at every point, the result has the same index sets as
$T$, and its entry at $a=(a_x)_{x\in X}$ is the sum of $(T\oplus T')(c)$
over the $2^{|X|}$ tuples $c$ in which each $c_x$ is $(a_x,1)$ or
$(a_x,2)$. The tuple with every $c_x=(a_x,1)$ contributes $T(a)$, the
tuple with every $c_x=(a_x,2)$ contributes $T'(a)$, and every other
tuple mixes the two copies and contributes $0$ by the definition of the
direct sum. So the result is $T+T'$, and
\[
 \Phi_X(T+T')\le\Phi_X(T\oplus T')=\Phi_X(T)+\Phi_X(T'),
\]
by the statements about local operations and direct sums in part~(i)
of \cref{spectral}. Since $\Phi_X(T)=2^{H(T)/\Delta(X)}$, this is
Property~\ref{prop:subadd}.

\paragraph{Prices on rectangles.}
The next proposition collects the facts about prices that the proof of
\cref{walsh} uses. Most of them appear in the overview in
\cref{prior,ideas}. Its proof fills in the details the overview omits.

\begin{proposition}[Rectangle estimates]\label{prices}
Let $G$ be a finite abelian group of order $N\ge2$, let $K$ be a field admissible for $G$, and let $F$ be the character table of $G$ over $K$, as defined before \cref{walsh}.
For each nonzero $N\times N$ matrix $M$ there is a price $P_M(h,w)$,
defined for $h,w\ge0$, with the following properties. Write $m=\log_2 N$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=4pt]
\item \emph{Adding dimensions.} Write $P_M(u)=P_M(h,w)$ for a pair
$u=(h,w)$ of dimensions. For all pairs $u=(h,w)$ and $v=(h',w')$ of
nonnegative reals,
\begin{equation}\label{sublinear}
                     P_M(u+v)\le P_M(u)+P_M(v).
\end{equation}
In coordinates, $P_M(h+h',w+w')\le P_M(h,w)+P_M(h',w')$.
\item \emph{Adding matrices.} Fix $h,w>0$ and set $\Delta=h+w$.
Write $\Phi_{h,w}(M)=2^{P_M(h,w)/\Delta}$ and $\Phi_{h,w}(0)=0$. Then
\begin{equation}\label{subadd}
   \Phi_{h,w}(L+S)\le\Phi_{h,w}(L)+\Phi_{h,w}(S).
\end{equation}
\item \emph{Collapsed rectangles.} On the axes,
\begin{equation}\label{collapse}
 P_M(0,w)=w\log\rank M,\qquad P_M(h,0)=h\log|\supp M|.
\end{equation}
\item \emph{Full rectangles.} For the character table $F$,
\begin{equation}\label{rectangle}
         P_M(h,w)\le P_F(h,w)=m\bigl(h+\sqrt{h^2+w^2}\bigr).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
OpenAI states the spectral plane theorem over
algebraically closed fields, so we work over the algebraic closure
$\overline K$ of $K$.\footnote{OpenAI's Lean version of the theorem,
\texttt{matrix\_spectral\_plane}~\cite{oailean}, holds over every
field, so our Lean proof does not need this step.} This loses nothing: a matrix with entries in $K$
has the same rank and support over $\overline K$, and $F$ is also the
character table of $G$ over $\overline K$. Let $H$ be
the price given by \cref{spectral} over $\overline K$. For a nonzero $N\times N$
matrix $M$, let $P_M(h,w)$ be the price of the tensor $C_M$ of
\cref{CM} when $i$ and $i'$ sit at the upper and lower left corners
$A=(0,h)$ and $A'=(0,0)$ of a rectangle, and $j$ and $j'$ sit at the
upper and lower right corners $B=(w,h)$ and $B'=(w,0)$
(\cref{fig:collapse}). This is the price $H(C_M)$ used in \cref{ideas}.
By translation invariance, we get the same price if we center the
rectangle at the origin, as in~\cite[Section~2.2]{fft}.

\emph{Adding dimensions.} The corners $A=(0,h)$, $A'=(0,0)$,
$B=(w,h)$ and $B'=(w,0)$ have coordinates that are linear functions of
the pair $u=(h,w)$. So $P_M(u)$ is the price of the fixed tensor $C_M$
at positions that depend linearly on $u$. By Property~\ref{prop:convex},
$u\mapsto P_M(u)$ is therefore convex, and since multiplying $u$ by
$\lambda\ge0$ multiplies all four positions by $\lambda$, we have
$P_M(\lambda u)=\lambda P_M(u)$. Hence
\[
 P_M(u+v)=2P_M\bigl(\tfrac12u+\tfrac12v\bigr)\le 2\bigl(\tfrac12P_M(u)+\tfrac12P_M(v)\bigr)=P_M(u)+P_M(v),
\]
which proves~\eqref{sublinear}.

\emph{Adding matrices.} For $h,w>0$ the four corners are distinct, and
their convex hull is the rectangle, with semiperimeter $\Delta=h+w$.
Since $C_{L+S}=C_L+C_S$, Property~\ref{prop:subadd} gives~\eqref{subadd}.

\emph{Collapsed rectangles.} When $h=0$ or $w=0$, but not both, the
indices of $C_M$ sit at two points at distance $d$, where $d=w$ or
$d=h$. As in \cref{ideas}, treating the indices at each point as a
single index makes $C_M$ a matrix $D$, with rows indexed by the indices
at the first point and columns indexed by the indices at the second.
Let $q=\rank D$. We show that the price of $C_M$ at these two points is
exactly $d\log q$.

First, the price of $C_M$ is at most $d\log q$. Write $D=UV$, where $U$
has $q$ columns and $V$ has $q$ rows. The copy tensor
$\mathrm{COPY}_q(\ell,\ell')$ with $\ell$ at the first point and
$\ell'$ at the second has price $d\log q$ by Property~\ref{prop:copy}.
Apply Property~\ref{prop:local} at the first point with the array
$\Gamma(\ell,e)=U_{e\ell}$, and at the second point with
$\Gamma'(\ell',f)=V_{\ell'f}$, where $e$ and $f$ are a row index and a
column index of $D$. The result is $\sum_\ell U_{e\ell}V_{\ell f}=D_{ef}$,
and these operations do not increase the price.

Second, the price of $C_M$ is at least $d\log q$. Choose invertible
matrices $U'$ and $V'$ such that $U'DV'$ is the $q\times q$ identity
matrix padded with zeros. Apply $U'$ at the first point and $V'$ at the
second, and then keep only the first $q$ values of each index. Each of
these steps is a local operation at a single point, so none of them
increases the price. Together they turn $D$ into $\mathrm{COPY}_q$,
whose price is $d\log q$, so the price of $C_M$ is at least $d\log q$.

It remains to compute $\rank D$. When $h=0$, the matrix $D$ has rows
indexed by $(i,i')$, columns indexed by $(j,j')$, and entries
$D_{(i,i'),(j,j')}=C_M(i,j,i',j')$. By \cref{CM}, every row with
$i\ne i'$ and every column with $j\ne j'$ is zero, and deleting them
leaves $M$. So $\rank D=\rank M$ and $P_M(0,w)=w\log\rank M$. When $w=0$,
the matrix $D$ has rows indexed by $(i,j)$, columns indexed by
$(i',j')$, and entries $D_{(i,j),(i',j')}=C_M(i,j,i',j')$. By
\cref{CM}, this is a diagonal matrix whose diagonal entries are the
entries of $M$, so $\rank D=|\supp M|$ and $P_M(h,0)=h\log|\supp M|$. When $h=w=0$
all four indices sit at one point, and both sides of~\eqref{collapse}
are $0$. This proves~\eqref{collapse}.

\emph{Full rectangles.} We first show that
$P_M(h,w)\le m(h+\sqrt{h^2+w^2})$ for every nonzero $M$, using the
construction in \cref{prior} (\cref{fig:collapse}, center). Let $O=(w/2,h/2)$ be the
center of the rectangle. Take $\mathrm{COPY}_N(i,i',k)$ with $i$ at $A$,
$i'$ at $A'$ and $k$ at $O$, and $\mathrm{COPY}_N(j,j',l)$ with $j$ at
$B$, $j'$ at $B'$ and $l$ at $O$. The triangle $AA'O$ has sides $h$,
$\tfrac12\sqrt{h^2+w^2}$ and $\tfrac12\sqrt{h^2+w^2}$, so its
semiperimeter is $\tfrac12(h+\sqrt{h^2+w^2})$, and the same holds for
$BB'O$. By Properties~\ref{prop:copy} and~\ref{prop:products}, the
product of the two copy tensors has price at most
$(h+\sqrt{h^2+w^2})\log N$. Applying Property~\ref{prop:local} at $O$
with the array $\Gamma(k,l)=M_{kl}$ and no new indices gives
$\sum_{k,l}\mathrm{COPY}_N(i,i',k)\,\mathrm{COPY}_N(j,j',l)\,M_{kl}=C_M(i,j,i',j')$. So
$P_M(h,w)\le m(h+\sqrt{h^2+w^2})$. Equality for the character table $F$
is OpenAI's rectangle formula~\cite[Theorem~2.2]{fft}, stated
in~\eqref{rectformula}; its hypothesis that $N$ is invertible in the
field holds because $K$ is admissible.
\end{proof}

%% file: sections/03_rigidity.tex
\section{The rigidity lower bound}\label{proof}

This section proves \cref{walsh} by making the comparison in
\cref{ideas} precise, and then extends it in \cref{weak} to matrices
that agree with $W_n$ on only slightly more than half of the entries,
as \cref{comm} requires.

\begin{proof}[Proof of \cref{walsh}]
Let $F$ be the character table of a finite abelian group $G$ of order
$N$ over an admissible field $K$, and write $m=\log_2N$. Suppose that
$F=L+S$, where $\rank L\le2^{\sqrt m/2}$ and $s=|\supp S|\le N^2/100$.
We derive a contradiction for all sufficiently large $m$.

Take the rectangle of height $1$ and width $w=2/\sqrt m$, so that its
semiperimeter is $\Delta=1+w$, and write $\Phi=\Phi_{1,w}$ as in
\cref{prices}(ii). By \eqref{subadd},
\begin{equation}\label{compare}
 \Phi(F)\le\Phi(L)+\Phi(S).
\end{equation}
We bound the three prices as in \cref{ideas}.

\emph{The price of $C_F$.} By \eqref{rectangle},
\[
 P_F(1,w)-2m=m\bigl(\sqrt{1+4/m}-1\bigr)
 =\frac{4}{\sqrt{1+4/m}+1},
\]
which tends to $2$ as $m\to\infty$.

\emph{The price of $C_L$.} Suppose $L\ne0$ and split $(1,w)=(1,0)+(0,w)$.
By \eqref{sublinear} and \eqref{collapse},
\[
 P_L(1,w)\le P_L(1,0)+P_L(0,w)=\log|\supp L|+w\log\rank L
 \le 2m+\frac{2}{\sqrt m}\cdot\frac{\sqrt m}2=2m+1,
\]
since $L$ has at most $N^2$ nonzero entries and $\rank L\le2^{\sqrt m/2}$.

\emph{The price of $C_S$.} Suppose $S\ne0$ and split
$(1,w)=(\tfrac12,0)+(\tfrac12,w)$. By \eqref{sublinear}, \eqref{collapse}
and \eqref{rectangle},
\[
 P_S(1,w)\le\tfrac12\log s+m\Bigl(\tfrac12+\sqrt{\tfrac14+w^2}\Bigr)
 \le(m-\log10)+m(1+w^2)=2m+4-\log10.
\]
Here $\tfrac12\log s\le\tfrac12\log(N^2/100)=m-\log10$,
$\sqrt{1/4+w^2}\le1/2+w^2$ because squaring the right side gives
$1/4+w^2+w^4$, and $mw^2=4$.

\emph{Comparing.} Substitute these bounds into \eqref{compare} and
divide by $2^{2m/\Delta}$. Since $\Phi(M)=2^{P_M(1,w)/\Delta}$ for
$M\ne0$ and $\Phi(0)=0$, we obtain
\[
 2^{(P_F(1,w)-2m)/\Delta}\le 2^{1/\Delta}+2^{(4-\log10)/\Delta}
\]
even if one summand is zero. As $m\to\infty$, $\Delta\to1$, so the
left side tends to $4$ and the right side tends to $2+16/10=3.6$.
Thus the inequality fails for all $m$ above an absolute threshold.
\end{proof}

\subsection{Matrices that agree with \texorpdfstring{$W_n$}{Wn} on more than half of the entries}\label{weak}

\Cref{walsh} concerns matrices that differ from $W_n$ in at most $1\%$
of the entries. The approximations in \cref{comm} are weaker. A
formula, deterministic or randomized, is approximated there by a
low-rank matrix that may differ from $W_n$ in a constant fraction of the
entries, up to almost $1/2$. The following lemma extends
\cref{walsh} to such matrices, with a smaller rank bound. We state it
over $\F_3$, the field used in \cref{comm}.

\begin{lemma}[Agreement]\label{agreement}
If a sign matrix $A$ of rank $r$
over $\F_3$ agrees with $W_n$ on at least a $1/2+\gamma$ fraction of
the entries, where $\gamma>0$, then
$\log(1+r)\ge c\gamma^2\sqrt n$ for an absolute constant $c>0$.
\end{lemma}

\begin{proof}
We amplify the agreement to $99/100$ and then apply \cref{walsh}. The
random translations below express the random self-reducibility of
$W_n$, which Alman and Williams use to relate rigidity to probabilistic
rank~\cite[Theorem~1.5]{aw}.

\emph{Random translations.} For $\alpha,\beta\in\F_2^n$, put
\[
 A^{\alpha,\beta}(x,y)=(-1)^{x\cdot\beta+\alpha\cdot y+\alpha\cdot\beta}\,A(x+\alpha,y+\beta).
\]
This matrix is obtained from $A$ by permuting the rows and the columns
and multiplying rows, columns and the whole matrix by signs, so it also
has rank $r$. The same operations take $W_n$ to itself, since
\[
 W_n(x+\alpha,y+\beta)=(-1)^{(x+\alpha)\cdot(y+\beta)}=W_n(x,y)\,(-1)^{x\cdot\beta+\alpha\cdot y+\alpha\cdot\beta}.
\]
So $A^{\alpha,\beta}$ agrees with $W_n$ at $(x,y)$ exactly when $A$ agrees with
$W_n$ at $(x+\alpha,y+\beta)$. If $\alpha$ and $\beta$ are independent and uniform, then for each fixed
entry $(x,y)$ the entry $(x+\alpha,y+\beta)$ is uniform. So $A^{\alpha,\beta}$ is correct
at each fixed entry with probability at least $1/2+\gamma$: the average
agreement of $A$ becomes agreement at every entry.

\emph{Majority vote.} Take an odd number $k$ of independent uniform
translations $A^{\alpha_1,\beta_1},\dots,A^{\alpha_k,\beta_k}$, and let $A^*$ be their
entrywise majority. At each entry the $k$ translates are independent,
and each is correct with probability at least $1/2+\gamma$. By
Hoeffding's inequality the majority is wrong with probability at most
$e^{-2k\gamma^2}$, which is at most $1/100$ for some $k=O(\gamma^{-2})$.

\emph{Rank of the majority.} Since $2$ is invertible in $\F_3$, for
$u,z\in\{\pm1\}^k$ the product $\prod_{i=1}^k\frac{1+z_iu_i}{2}$ is $1$ if
$u=z$ and $0$ otherwise. So
$\mathrm{Maj}(u)=\sum_z\mathrm{Maj}(z)\prod_i\frac{1+z_iu_i}{2}$, and
expanding the products writes $\mathrm{Maj}(u)$ as a linear combination
of the monomials $\prod_{i\in T}u_i$ for $T\subseteq\{1,\dots,k\}$.
Applied entrywise, this writes $A^*$ as a linear combination of the
entrywise products $\prod_{i\in T}A^{\alpha_i,\beta_i}$. An entrywise product of
matrices of ranks $r_1$ and $r_2$ has rank at most $r_1r_2$, as one sees
by writing both as sums of rank-$1$ matrices. So the term for $T$ has
rank at most $r^{|T|}$, and
\[
 \rank A^*\le\sum_{j=0}^k\binom kj r^j=(1+r)^k.
\]

\emph{Conclusion.} Each entry of $A^*$ is wrong with probability at most
$1/100$, so some choice of the translations gives a matrix $A^*$ that
differs from $W_n$ in at most $4^n/100$ entries. Let $N_0$ be the
absolute constant of \cref{walsh}. If $2^n\ge N_0$, then \cref{walsh}
over $\F_3$ shows that $\rank A^*>2^{\sqrt n/2}$. Hence
$k\log(1+r)\ge\log\rank A^*>\sqrt n/2$, and since $k=O(\gamma^{-2})$, we
get $\log(1+r)\ge c\gamma^2\sqrt n$. If $2^n<N_0$, then $n$ is at most an
absolute constant, and the bound holds after shrinking $c$, because
$r\ge1$ gives $\log(1+r)\ge1$ and $\gamma\le1/2$.
\end{proof}

%% file: sections/04_communication.tex
\section{From rigidity to communication complexity}\label{comm}

A \emph{randomized rectangle formula} is an input-independent
distribution on AND/OR formulas of arbitrary fan-in whose leaves are
rectangle indicators or their complements. We count depth from the
leaves, with a single gate at depth $1$. Bounds on depth and leaf
count apply to each formula in the distribution.

\begin{theorem}[Size and depth]\label{depth}
If a randomized rectangle formula
with at most $s$ leaves and depth at most $d\ge1$ computes $\IP_n$ with
probability at least $1/2+\eta$ over uniform inputs and its own randomness,
where $0<\eta\le1/2$, then for a constant $C_\eta$ depending only on $\eta$,
\begin{equation}\label{size}
      \sqrt n\le\left[C_\eta\left(1+\frac{\log s}{d}\right)\right]^d.
\end{equation}
\end{theorem}

\begin{proof}
By averaging over the distribution, some formula in its support succeeds with probability at least $1/2+\eta$ on uniform inputs. Fix such a formula.
Set $\eps=\eta/2$. At each vertex we construct a random Boolean matrix
over $\F_3$ that computes the subformula with error at most $\eps$ at
each input. Let $R$ be its maximum rank over all outcomes and put $T=\log(2+R)$.
At a leaf $T\le2$, since a rectangle has rank at most $1$ and its
complement at most $2$.

\smallskip\noindent\textbf{One gate.}
For OR on bits $z$, take $k=\lceil\log_3(2/\eps)\rceil$ independent
uniform linear forms over $\F_3$ and use the probabilistic polynomial
of Razborov's argument~\cite{raz,wun},
\[
                1-\prod_{j=1}^k\bigl(1-\ell_j(z)^2\bigr).
\]
The output is a bit. At $z=0$ it is $0$. At a fixed $z\ne0$ each
form is uniform, so the error is $3^{-k}\le\eps/2$. Complementing
inputs and output handles AND. Both polynomials have degree at most $D=2k$.

\smallskip\noindent\textbf{One subtree.}
We adapt the amplification of Rossman and Srinivasan~\cite[Theorem~3.8]{ross} to rank. Suppose a vertex has $s'$ leaves below
it and its children have $s_i$ leaves. Put $w_i=s_i/s'$. For child $i$
take a majority of $k_i=O_\eta(1+\log(1/w_i))$ independent samples.
Since $\eps\le1/4$, Hoeffding's inequality lets us choose $k_i$ odd
and large enough to reduce its error to $\eps w_i/2$. As $\sum_i w_i=1$,
some child is wrong with probability at most $\eps/2$, and on correct
child bits the gate polynomial errs with probability at most $\eps/2$.
So the error at the vertex is at most $\eps$.

As in \cref{agreement}, the amplified ranks are at most
$R'_i=(1+R_i)^{k_i}$, now interpolating on $\{0,1\}^{k_i}$.
Expanding the gate polynomial and padding products with ones gives
rank at most $(1+\sum_i R'_i)^D$. To avoid a factor that depends on the
number of children, bound a weighted average by its largest term,
\[
     1+\sum_i R'_i=\sum_i w_i\left(1+\frac{R'_i}{w_i}\right)
       \le\max_i\frac{1+R'_i}{w_i}.
\]
Taking logarithms and using $\log(1+R'_i)\le 1+k_i T_i$ gives
\[
 T_{\rm parent}\le C'_\eta\max_i\bigl\{(1+\log(1/w_i))T_i\bigr\}.
\]

\smallskip\noindent\textbf{One path.}
Starting at the root, repeatedly move to a child that attains the
maximum in the last display. The logarithms of the successive
leaf-count ratios telescope to at most $\log s$. Pad a shorter path with
ratios of $1$. Taking $C'_\eta\ge1$ and applying the arithmetic--geometric
mean inequality gives
\[
 T_{\rm root}\le2\left[C'_\eta\left(1+\frac{\log s}{d}\right)\right]^d.
\]
Some realization $Y$ errs on at most an $\eps$ fraction of all pairs
relative to the fixed formula. Thus $J-2Y$, with $J$ the all-ones
matrix, agrees with $W_n$ on at least a $1/2+\eta/2$ fraction and has
rank at most $1+R_{\rm root}$. By \cref{agreement},
$T_{\rm root}\ge c(\eta/2)^2\sqrt n$. Increasing the constant proves
\eqref{size}.
\end{proof}

\subsection{The communication polynomial hierarchy and Arthur--Merlin communication protocols}\label{amproof}

We use the definition of Razborov and Sherstov~\cite[Definition~7.3]{rs}. A function is in $\PH$ if it is computed by AND/OR formulas of constant depth whose leaves are rectangles or their complements and whose gates have fan-in at most $2^{(\log n)^{O(1)}}$. It is in $\PS$ if it is computed by such formulas of depth $(\log n)^{O(1)}$. With constant or polylogarithmic depth, bounding the fan-in by $2^{(\log n)^{O(1)}}$ is equivalent to bounding the size by $2^{(\log n)^{O(1)}}$. A complemented rectangle is the union of two rectangles, since $\neg(a(x)\wedge b(y))=\neg a(x)\lor\neg b(y)$, so allowing complements at the leaves changes the depth by at most $1$.

\begin{proof}[Proof of \cref{main}]
At each fixed depth $d$, \eqref{size} with $\eta=1/2$ gives
$s=2^{\Omega_d(n^{1/(2d)})}$. A depth-$d$ formula of quasipolynomial
fan-in has quasipolynomially many leaves, a contradiction for large $n$.
Thus $\IP\notin\PH$. The balanced XOR construction in the introduction
gives $\IP\in\PS$.
\end{proof}

\paragraph{How much depth inner product needs.}
The bound \eqref{size} determines, up to constant factors, the depth
that a formula of a given fan-in needs to compute $\IP_n$. For fan-in
$B\ge2$, we have $s\le B^d$. Consequently, for fixed $0<\eta\le1/2$, the
minimum depth of a randomized rectangle formula of fan-in at most $B$
that computes $\IP_n$ with probability at least $1/2+\eta$ on uniform
inputs is, as $n$ grows,
\[
                     \Theta_\eta\left(1+\frac{\log n}{\log\log(2B)}\right).
\]
A single leaf fails for large $n$ by \eqref{size} with $s=d=1$.
For $d\ge1$, substituting $s\le B^d$ into \eqref{size} gives the lower
bound on the depth, even for circuits, since unrolling preserves depth and fan-in.
For the matching upper bound group the bits $x_i y_i$ into blocks
of size at most $k=1+\lfloor\log B\rfloor$ and iterate on the block
parities. Given the child bits and their complements, either value
of a block parity is tested by an OR of at most $2^{k-1}$ ANDs of
at most $k$ literals. Both fan-ins are at most $B$. This computes
$\IP_n$ exactly in depth at most $2\lceil\log_k n\rceil$.
Since $\log k=\Theta(\log\log(2B))$, this proves the claim.

Thus with quasipolynomial fan-in the optimal depth is of order
$\log n/\log\log n$. For formulas of polynomial \emph{size}, it is of
order $\log n$. Indeed, if $s=n^{O(1)}$ and $d=o(\log n)$ along a
subsequence, the logarithm of the right side of \eqref{size} is
$o(\log n)$, a contradiction. The binary XOR construction has
polynomial size, as each expansion uses at most four child formulas.

\begin{proof}[Proof of \cref{am}]
Consider a public-coin Arthur--Merlin communication protocol for $\IP_n$ of cost $c$. For each public string $\omega$, let
$U_\omega(x,y)=1$ if some certificate makes the verifier accept.
Since Merlin sees $\omega$ before choosing the certificate,
\[
 \Pr_\omega[U_\omega(x,y)=1]
 \begin{cases}
 \ge 2/3 &\text{if }\IP_n(x,y)=1,\\
 \le 1/3 &\text{if }\IP_n(x,y)=0.
 \end{cases}
\]
For a fixed certificate and accepting transcript, consistency with
Alice's messages is a test on $x$ alone and consistency with Bob's
messages is a test on $y$ alone. The pairs passing both tests form a
rectangle. There are fewer than $2^{c+1}$ possible certificates and
at most $2^c$ leaves in each verification tree. Thus $U_\omega$ is
an OR of at most $2^{2c+1}$ rectangles. An empty union can be represented
by the empty rectangle.

This is a randomized depth-$1$ formula with success at least $2/3$
on each input. Taking $d=1$ and $\eta=1/6$ in \eqref{size} gives
$c=\Omega(\sqrt n)$, independently of the length of the public string.
\end{proof}

G\"o\"os, Pitassi, and Watson~\cite[Section~2.2]{gpwam} use independent
random strings for Alice and Bob, both visible to Merlin, with
completeness $1$ and soundness $1/2$. For fixed strings, their $M$
possible proofs give a union of $M$ rectangles at cost
$\lceil\log M\rceil$. Making both strings public preserves this union.
Requiring acceptance in two independent runs gives a union of at most
$M^2$ rectangles, preserves perfect completeness, and reduces
soundness to at most $1/4$. Hence \eqref{size} gives the same lower
bound in their convention.

%% file: disclosure-and-acknowledgments.tex
\section*{AI disclosure}
We used \mbox{GPT-6.3 Astra} extensively in developing and synthesizing the
results in this paper. We used \mbox{GPT-6.3 Astra} and Claude Opus~5.5 to
produce the Lean formalization.

\section*{Acknowledgments}
This work was conducted while Kominers was visiting the Technological
Innovation, Entrepreneurship, and Strategic Management (TIES) Group at
the MIT Sloan School of Management. He greatly \mbox{appreciates their hospitality.}

%% file: sections/references.tex
\begingroup
\raggedright
\small
\newcommand{\etalchar}[1]{$^{#1}$}

\endgroup

%% file: sections/05_appendix.tex
\section{Rigidity upper bounds for Walsh--Hadamard matrices}\label{upper}

This appendix proves the upper bounds of \cref{upperprop}: changing
at most $1\%$ of the entries of $W_n$ can bring its rank down to
$2^{O(\sqrt{n\log n})}$ over every field, and to
$2^{\sqrt n\,2^{O(\log^*n)}}$ in fixed odd characteristic. These only
slightly refine the bound $2^{O(\sqrt n\log n)}$ of Alman and
Williams~\cite[Theorem~1.2]{aw}: part~(i) replaces the factor $\log n$
in the exponent by $\sqrt{\log n}$, and part~(ii) nearly removes it.
Both constructions are randomized. They give a random low-rank matrix that
agrees with $W_n$ with probability at least $99/100$ at each entry, and
some outcome of the randomness then differs from $W_n$ in at most
$4^n/100$ entries.

\paragraph{Every field.}
Alman and Williams~\cite[Theorem~1.2 and Appendix~A]{aw} write inner
product as the parity of the $n$ bits $x_iy_i$ and apply a
probabilistic polynomial for symmetric functions. We instead
interpolate on the parities of blocks of coordinates, which reduces the
number of bits at the expense of a larger rank per bit.

\begin{proof}[Proof of \cref{upperprop}(i)]
Let $n\ge2$, set $b=\lceil\log n\rceil$, and partition the coordinates
into $k=\lceil n/b\rceil$ blocks of size at most $b$. Let $Z_i(x,y)$
be the inner product modulo~$2$ on the $i$th block. Flip each block bit
independently with probability $1/2$, using the same flips for every
entry. In other words, for independent uniform bits $\sigma_i$, put
\[
       B_i=Z_i\oplus\sigma_i,\qquad T=\sum_{i=1}^k B_i,
       \qquad W_n=(-1)^{\sum_i\sigma_i}(-1)^T,
\]
where the sum defining $T$ is over the integers. For every fixed input,
$T$ has distribution $\operatorname{Bin}(k,1/2)$. With probability at
least $99/100$ it lies within $5\sqrt k$ of $k/2$ by Chebyshev's
inequality. Write $\{a,\ldots,a+D\}$ for the integers in this interval
between $0$ and $k$, so $D\le10\sqrt k$.

Over any field we can match $(-1)^T$ on this interval by
$\sum_{j=0}^D c_j\binom Tj$, interpreting the binomial coefficients
as integers before mapping them into the field. Indeed, the matrix
$(\binom{a+i}{j})_{0\le i,j\le D}$ has determinant $1$. Starting at the bottom, subtract each preceding row from the next.
By Pascal's identity, expansion along the first column then reduces
$D$ by $1$.

For fixed flips, multiply this interpolant by $(-1)^{\sum_i\sigma_i}$.
Each $\binom Tj$ is the sum of all products of $j$ distinct block bits.
Each product depends on at most $bj$ coordinates of $x$, so its matrix
has at most $2^{bj}$ distinct rows. The resulting matrix has rank at most
\[
     \sum_{j=0}^D\binom kj 2^{bj}
       \le (1+k2^b)^D
       =2^{O(\sqrt k\log n)}
       =2^{O(\sqrt{n\log n})}.
\]
Since the error probability at each entry is at most $1/100$, some
choice of the flips gives at most $4^n/100$ errors.
\end{proof}

\paragraph{Odd characteristic.}
The interpolant in part~(i) need not take values in $\{\pm1\}$ outside its interval.
In odd characteristic we modify the construction so that its
approximations take only the values $\pm1$, and then apply it
recursively. A \emph{random sign matrix} is a probability distribution over
matrices with entries $\pm1$.

\begin{proof}[Proof of \cref{upperprop}(ii)]
Let $K$ have characteristic $p$. Let $\mathcal R(n)$ be the least $r$ such that
some random sign matrix of rank at most $r$ over $K$ agrees with $W_n$
with probability at least $99/100$ at each fixed entry. By averaging over
the entries, some matrix in its support differs from $W_n$ in at most
$4^n/100$ entries, so it suffices to bound $\mathcal R(n)$. Trivially
$\mathcal R(n)\le2^n$.

\emph{Blocks.} Let $n$ be large, set $b=\lceil(\log n)^2\rceil$, and
partition the coordinates into $k=\lceil n/b\rceil$ blocks
$I_1,\dots,I_k$ of size at most $b$. Let
$Y_i(x,y)=(-1)^{x_{I_i}\cdot y_{I_i}}$, where $x_{I_i}$ and $y_{I_i}$ are
the restrictions of $x$ and $y$ to $I_i$, so that $W_n=\prod_iY_i$
entrywise. Put $r=\mathcal R(b)$. Applying a random sign matrix for $W_b$ of
rank at most $r$ to $(x_{I_i},y_{I_i})$, padded with zeros, gives a random sign
matrix of rank at most $r$ that agrees with $Y_i$ with probability at
least $99/100$ at each entry.

\emph{Estimates.} For each block $i$ we form estimates
$E_{i,0},\dots,E_{i,b}$ of $Y_i$, using independent randomness for
different blocks and steps. Set $E_{i,0}=1$ and $E_{i,b}=Y_i$. For
$0<j<b$, let $E_{i,j}$ be the majority of $2j-1$ independent samples of
the random sign matrix for $Y_i$. The majority is wrong only if at least
$j$ samples are wrong, so at each entry
$\Pr[E_{i,j}\ne Y_i]\le\binom{2j-1}{j}100^{-j}\le25^{-j}$.

\emph{Counting changes.} Let $C_{ij}\in\{0,1\}$ indicate that
$E_{i,j}\ne E_{i,j-1}$. Since $E_{i,0}=1$ and $E_{i,b}=Y_i$, we have
$Y_i=\prod_{j=1}^b(-1)^{C_{ij}}$. A change at step $j$ requires
$E_{i,j}$ or $E_{i,j-1}$ to be wrong, so
$\Pr[C_{ij}=1]\le2\cdot25^{1-j}$. Choose independent uniform signs
$\tau_{ij}\in\{\pm1\}$ and put $S_j=\sum_i\tau_{ij}C_{ij}$, an
integer. Since $S_j\equiv\sum_iC_{ij}\pmod 2$,
\begin{equation}\label{signedcount}
 W_n=\prod_{j=1}^b(-1)^{S_j}.
\end{equation}
At each fixed entry the cross terms vanish in expectation, so
$\mathbb ES_j^2=\sum_i\Pr[C_{ij}=1]\le2k\,25^{1-j}$. Put
$D_j=20\sqrt k\,2^{1-j}$. By Chebyshev's inequality and a union bound,
the probability that $|S_j|>D_j$ for some $j$ is at most
\[
 \sum_{j\ge1}\frac{2k\,25^{1-j}}{D_j^2}
 =\frac1{200}\sum_{j\ge1}\Bigl(\frac4{25}\Bigr)^{j-1}<\frac1{100}.
\]

\emph{Recovering the parity.} Let $P_j$ be the least power of $p$
that exceeds $2D_j$, so $P_j=1$ if $2D_j<1$. In the ring
$A_j=\F_p[z]/(z^{P_j})$ we have $(1+z)^{P_j}=1+z^{P_j}=1$. So $1+z$
is a unit, and $(1+z)^s$ depends only on $s$ modulo $P_j$. Since
$C_{ij}\in\{0,1\}$,
\[
 Q_j=\prod_i\bigl(1+C_{ij}\bigl((1+z)^{\tau_{ij}}-1\bigr)\bigr)
     =(1+z)^{S_j}.
\]
The elements $(1+z)^a$ for $0\le a<P_j$ are polynomials of degrees
$0,\dots,P_j-1$, so they form a basis of $A_j$. Let
$\lambda_j:A_j\to\F_p$ be the linear functional with
$\lambda_j((1+z)^a)=(-1)^s$ if $a\equiv s\pmod{P_j}$ for an integer $s$
with $|s|\le D_j$, and $\lambda_j((1+z)^a)=1$ otherwise. Such an $s$ is
unique when it exists, since $P_j>2D_j$. Thus $\lambda_j(Q_j)=\pm1$
always, and $\lambda_j(Q_j)=(-1)^{S_j}$ whenever $|S_j|\le D_j$. By
\eqref{signedcount}, the entrywise product of the matrices
$\lambda_j(Q_j)$ over $j$ is a random sign matrix that agrees with $W_n$
with probability at least $99/100$ at each entry.

\emph{Rank.} Each factor $(1+z)^{\tau}-1$ is a multiple of $z$, where
$(1+z)^{-1}=(1+z)^{P_j-1}$. In the expansion of $Q_j$, the product of
the $C_{ij}$ over a set $J$ of blocks therefore carries a multiple of
$z^{|J|}$, which vanishes when $|J|\ge P_j$. So
\[
 \lambda_j(Q_j)=\sum_{|J|<P_j}c_J\prod_{i\in J}C_{ij},
\]
where the coefficients $c_J\in\F_p$ depend only on the signs. An
entrywise product of matrices of ranks $r_1,r_2$ has rank at most
$r_1r_2$. For $0<j<b$, $E_{i,j}$ is a function of $2j-1$ sign matrices
of rank at most $r$. Since $2$ is invertible in $K$, this function is a
multilinear polynomial with at most $2^{2j-1}$ monomials, so
$\rank E_{i,j}\le(2r)^{2j-1}$. Also $\rank E_{i,b}\le2^b\le(2r)^{2b}$.
Since $C_{ij}=(1-E_{i,j}E_{i,j-1})/2$, it has rank at most
$\rho_j=1+(2r)^{4j}$. Hence
\[
 \rank\lambda_j(Q_j)\le\sum_{d=0}^{P_j-1}\binom kd\rho_j^d
 \le(1+k\rho_j)^{P_j-1}.
\]
Using $P_j-1\le2pD_j$, $\sum_jD_j\le40\sqrt k$ and
$\sum_jjD_j\le80\sqrt k$, we get
\[
 \log(2\mathcal R(n))\le1+\sum_{j=1}^b(P_j-1)\log(2k\rho_j)
 \le \kappa p\sqrt k\,\bigl(\log k+\log(2\mathcal R(b))\bigr)
\]
for an absolute constant $\kappa$.

\emph{Recursion.} Put $h(n)=1+\log(2\mathcal R(n))/\sqrt n$. Since $kb\le2n$
and $\log k\le\log n\le\sqrt b$, the last display gives
$h(n)\le \kappa'p\,h(b)$ for all large $n$, with $\kappa'$ absolute. For large
$n$, applying $n\mapsto\lceil(\log n)^2\rceil$ twice gives at most
$\log n$, so $O(\log^*n)$ applications reach a constant. Therefore
$h(n)\le(\kappa'p)^{O(\log^*n)}$ and
$\log \mathcal R(n)\le\sqrt n\,2^{O_p(\log^*n)}$.
\end{proof}